\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Which separability properties of Werner states survive a change of dimension?},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[lemma]{Remark}
\newtheorem{example}[lemma]{Example}
\newcommand{\CC}{\mathbb C}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\lvert #1\rangle\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ran}{\operatorname{ran}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Werner states and changes of dimension]{Which separability properties of Werner states survive a change of dimension?}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 12, 2026}
\begin{document}

\newcommand{\Ha}{H_a}
\newcommand{\ppt}{\mathrm{PPT}}
\newcommand{\sep}{\mathrm{Sep}}
\newcommand{\alt}{\operatorname{Alt}}
\newcommand{\Tw}{\mathcal T}
\newcommand{\mat}{\operatorname{Mat}}
\newcommand{\Om}{\Omega}
\newcommand{\atan}[1]{\frac{3#1-2}{11#1-10}}
\begin{abstract}
Compare multipartite Werner states in different local dimensions
by fixing every permutation expectation. Huber, Klep, Magron and
Vol\v ci\v c proved that full separability is unchanged.
We determine precisely which fixed partitions retain this property.
For bipartitions, the answer is exactly the cuts isolating one
site, for both separability and positive partial transpose.
For partitions with three or more blocks, descent to qubits has an
additional rigidity. We derive classifications for entanglement
depth and the number of separable groups. We give a four-party
family whose singleton cuts are separable in every dimension.
Its three balanced cuts become separable together at an arbitrary
dimension threshold, with all permutation data realizable on qubits. We also give a state in every order
at least four whose smaller-dimensional realization is outside the
convex hull of all positive-partial-transpose cuts.
\end{abstract}
\maketitle

\section{What can change when the permutation data agree?}

Throughout, local dimensions are integers at least two.
A Werner state on $n$ sites of local dimension $a$ is a trace-one
positive operator $\rho_a$ on $H_a^{\otimes n}$, $H_a=\CC^a$,
commuting with $U^{\otimes n}$ for every $U\in\mathrm U(a)$.
For $\pi\in S_n$ let $V_\pi$ move position $i$ to $\pi(i)$.
Two such states are \emph{matched} if
\[
                    y_\pi=\tr(\rho_a V_\pi)
\]
is the same for every $\pi$ in both dimensions. We allow complex
moments. We always assume that \emph{both} states exist.
Holding the coefficients in a permutation expansion of a density
matrix fixed would be a different operation.

A partition $\mathcal P$ consists of disjoint nonempty groups of
sites covering all $n$ positions. A state is $\mathcal P$-separable
if it is a convex combination of products over those groups.
Entanglement inside the groups is allowed. A bipartition is a cut.
A state is biseparable if it is a mixture of states separable
across cuts that may vary in the mixture. Otherwise it is genuinely
multipartite entangled. We call a state PPT on a cut if its partial
transpose on one side is positive semidefinite, and a PPT mixture
if it is a convex combination of states PPT on possibly different
cuts \cite{JMG}. Biseparable states are PPT mixtures.

\begin{theorem}\label{thm:partition}
Fix $2\le d<D$ and a partition $\mathcal P$. The following
statements are equivalent.
\begin{enumerate}
 \item Every matched pair $\rho_d,\rho_D$ agrees on
       $\mathcal P$-separability.
 \item At most one group has more than one site, or $d=2$ and
       $\mathcal P$ has at least three groups.
\end{enumerate}
For a fixed cut, both separability and PPT are individually
dimension independent exactly when one side is a singleton.
\end{theorem}

\begin{theorem}\label{thm:mixtures}
For every $2\le d<D$ and $n\ge4$, there are matched states for
which $\rho_D$ is separable on a $2\mid n-2$ cut and $\rho_d$ is
outside the PPT mixtures. For $n=2,3$, biseparability and
membership in the PPT mixtures are each dimension independent.
\end{theorem}

\subsection{The smallest example}
On four sites the five conjugacy classes are denoted by
$e,2,3,22,4$ (fixed points omitted). Consider central moments
\begin{equation}\label{eq:line}
               (1,x,c,x,c),\qquad c=(3x-1)/2 .
\end{equation}
In particular these are moments of a state invariant also under
permuting sites. Put $x_a=\atan a$.

\begin{theorem}\label{thm:line}
For $1/4\le x\le1/3$ the data \eqref{eq:line} define a unique
Werner state in every dimension $a\ge2$. It is separable across
each singleton cut throughout this interval. The following are
equivalent.
\begin{enumerate}
\item $x\ge x_a$.
\item It is PPT on a balanced cut.
\item It is separable across every fixed bipartition.
\end{enumerate}
Full separability holds exactly at $x=1/3$.
\end{theorem}

For example at $x=7/23$ the qubit state is NPT on all balanced
cuts, while its qutrit match is separable on each of the seven
cuts. The product decomposition can depend on the cut.
Neither state is fully separable. More generally, taking $x=x_D$
gives the exact transition at any prescribed integer $D\ge3$.
The required local dimension of the moments stays at two.
In particular this is a separation of the all-cut PPT sets even on
their common two-row part. It sharpens the dimension examples of
\cite{WB} on this common support.

\subsection{Context}
Eggeling and Werner use permutation data both for tripartite
entanglement \cite{EW} and in data hiding \cite{EW2}.
Huber, Klep, Magron and Vol\v ci\v c \cite[Corollary~5]{HKMV}
prove dimension independence of \emph{full} separability, written
in their coordinates $\mu_a(r)$ with $r\in J_d$. Their coordinates
fix precisely the moments used here. In \cite{EW} the word
biseparable refers to a specified cut. Our mixture convention
allows the cut to vary. The results above concern both notions
and separate them from full separability.

\section{A four-site threshold on two-row support}
\label{sec:line}

We prove Theorem~\ref{thm:line} first. Write $\Tw_a$ for averaging
over collective unitaries with normalized Haar measure. By
Schur--Weyl duality the invariant operators are the span of the
permutations, so the moments determine the state. Twirling
preserves products across a fixed partition in the convex sense,
and preserves positivity under each partial transpose.

Use the two letters $0,1$ and put
\[
 s=(\ket{01}-\ket{10})/\sqrt2,\qquad
 M_a=\frac{1}{\sqrt a}\sum_{i=0}^{a-1}\ket{ii}.
\]
A vector in an ensemble stands for its rank-one projector.
First use the following ensemble and twirl. The last line is also
averaged over the six permutations of sites $2,3,4$.
\[
\begin{array}{c|c}
 \text{vector}&\text{weight}\\ \hline
 \ket{0000}&(4x-1)/3\\
 \ket{0111}&(1-x)/3\\
 \ket0\otimes s\otimes\ket1&1-x
\end{array}
\]
All products split off the first site. To check the moments directly,
average the last seed over the indicated three sites. For a
transposition meeting the first site it gives $1/3$, for another
transposition it gives zero. On a three-cycle meeting the first site
it gives $-1/6$, on one avoiding it $-1/2$. On double transpositions
and four-cycles the values are $1/3,-1/6$, respectively.
These entries follow by taking the signed overlap of the two words
$0011,0101$ with their images. The second line contributes one for
permutations fixing the first site and zero otherwise. Combining
the lines gives \eqref{eq:line}. This proves existence in every
dimension and separability for every singleton by centrality.

For the balanced cut $12|34$, abbreviate $z=\ket{00}$,
$w=\ket{11}$. At $x=x_a$ twirl the following ensemble with weights
divided by $11a-10$.
\[
\begin{array}{c|c}
  M_a\otimes M_a & a\\
  z\otimes w &4(a-1)\\
  s\otimes z &2(a-1)\\
  z\otimes s &2(a-1)\\
  s\otimes s &2(a-1).
\end{array}
\]
The following check uses the average of the third and fourth
rows as one line. For a transposition between groups the value
is the trace of the product of the one-site reductions. A
within-group swap on either end multiplies by the symmetry sign
of that pair. A group exchange gives the squared overlap of the
pair vectors. These rules give the entire table.
\[
\begin{array}{c|rrrrrrr}
 & (12)&(13)&(123)&(12)(34)&(13)(24)&(1234)&(1324)\\ \hline
 M_a,M_a &1&1/a&1/a&1&1&1/a&1\\
 z,w &1&0&0&1&0&0&0\\
 s,z\text{ or }z,s&0&1/2&0&-1&0&-1/2&0\\
 s,s&-1&1/2&-1/2&1&1&1/2&-1
\end{array}
\]
The representatives and the identity exhaust the permutations up
to conjugation by pair symmetries and exchange of the groups for
these expectations. The weighted sums give \eqref{eq:line}.
At $x=1/3$ one may use the fully separable twirl of $\ket{0011}$
averaged over permutations. Interpolation proves sufficiency in
the whole asserted range.

For necessity project each pair locally onto its symmetric space.
Write $P=(I+V_{(12)})(I+V_{(34)})/4$ and put $\sigma=P\rho_a P$.
The trace, one-cross-swap and two-cross-swap moments are
\[
     \tr\sigma=\frac{1+3x}{4},\qquad
     f_1=\frac{11x-3}{8},\qquad f_2=\frac{5x-1}{4}.
\]
Indeed the compression commutes with the central state, so expand
one copy of $P$ in each trace. The projection preserves PPT
across the displayed cut. On partial transpose of the first pair,
a cross swap becomes $\proj{\Omega}$, where
$\Omega=\sum_i\ket{ii}$ has squared norm $a$. Positivity implies
$f_2\le a f_1$ by bounding the second factor by $aI$.
This is precisely $(11a-10)x\ge3a-2$.

Finally every triple has alternating projection of expectation
$(1-3x+2c)/6=0$. Thus in a fully separable decomposition every
product has all triples linearly dependent, since the alternating
projection is positive. Its four unit vectors $v_i$ span at most
a plane. With $T=\sum_i\proj{v_i}$, the bound
$\tr T^2\ge(\tr T)^2/2=8$ gives
\[
             \sum_{i<j}|\ip{v_i}{v_j}|^2\ge2 .
\]
Our six transposition moments all equal $x$, forcing $x\ge1/3$.
This completes Theorem~\ref{thm:line}.

A second obstruction uses only the Gram matrix $G$ of four unit
vectors. The polynomial
$\tr((G-2I)G(G-2I))$ is nonnegative. For a fully separable ensemble
with moments \eqref{eq:line}, the averages of $\tr G,\tr G^2$ and
$\tr G^3$ are $4,4+12x,4+36x+24c$, respectively, by grouping
the triples of indices according to repetitions. The averaged
polynomial is therefore $24x-8$. In particular, the threshold
also has a direct dimension-free witness.

\begin{remark}
The balanced test just used is the two-pair overlap inequality
in \cite[Example~7]{VW}. The identical maximally entangled pair
seed also occurs there. The balanced test reproduces the witness of \cite[Theorem~3]{WB}
up to scale. With residual slots in group order, the sum of the four
single contractions is $4 C_0 P$ for a fixed one $C_0$. Thus the
earlier $B_\delta$ evaluates to $16(f_1-f_2/\delta)$ here, since
$P$ is local and real. The five-class family, the matching
singleton ensemble and the dimension threshold involve all
permutations for one common unitary action. The ordinary Schur support stays within two rows.
\end{remark}

\section{Descent of permutation data}\label{sec:height}
We give the underlying transfer argument to make the support
condition explicit. The \emph{height} of a tensor or state means
the largest number of rows of a Young diagram occurring in its
support under the action of $S_n$. Let $\alt_I$ denote the
orthogonal alternating projector on the positions $I$.

\begin{lemma}\label{lem:height}
A Werner state in dimension $D$ has a match in $d\le D$ exactly
when its height is at most $d$, equivalently when
$\tr(\rho_D\alt_I)=0$ for every $|I|=d+1$.
Ascending from $d$ to $D$ always preserves the moments and the
properties of separability and PPT on any fixed cut.
\end{lemma}
\begin{proof}
By Schur--Weyl duality an invariant density has blocks
$I_{U_\lambda}/\dim U_\lambda\otimes B_\lambda$ with
$B_\lambda\succeq0$ on the permutation modules. The moments
determine precisely the $B_\lambda$, since the group algebra
acts as the full matrix algebra on each of these irreducibles.
Only the availability of the labels $\lambda$ depends on dimension.
By the branching rule the restriction to $S_{d+1}$ contains its
sign representation precisely for labels of height greater than
$d$. The conjugates of the projection onto that component span,
by their ranges, every such irreducible. Positivity proves the
alternator characterization. To ascend, embed each system by the
same isometry, then twirl. This keeps every permutation expectation
and preserves all the indicated convex properties.
\end{proof}

Whenever a matched upper state is a mixture, each term has the
same height bound by nonnegativity of the forbidden alternating
projections. The terms need not be invariant. Twirl them separately
and descend the resulting moments. This observation will also
handle mixtures in which different terms use different partitions.
It applies to marginals because each permutation on surviving
positions is a permutation on all positions with the rest fixed.

\subsection{Extensions supported on symmetric powers}
Select $s$ individual sites and assign each a number $m_i\ge1$
of copies. Leave all other positions alone. A Bose extension
has support on the symmetric power of the copies of each selected
site, with the original state as its one-copy marginal. This is
a support condition, stronger than invariance under permutations
of the copies.

\begin{theorem}\label{thm:bose}
Every fixed list of copy numbers admits a simultaneous Bose extension
in dimension $D$ if and only if it does in dimension $d$, for matched
Werner states. The equivalence also holds with any specified
singleton PPT constraints on the extension.
\end{theorem}
\begin{proof}
For descent twirl the entire extension. The marginal is unchanged.
Any $d+1$ slots contain either two copies from one group, whose
alternator vanishes by symmetry, or at most one copy from each.
In the second case the alternating expectation is zero by
Lemma~\ref{lem:height} on the marginal. Hence the extension itself
has height at most $d$. Descend it by that lemma. The symmetric
projections of the copy groups are sums of permutations. They
retain expectation one, so the descended extension has the required
support. Its marginal has the prescribed moments, hence equals
$\rho_d$. The reverse direction is embedding followed by twirling.
For singleton PPT apply Theorem~\ref{thm:single} below on the
enlarged set of sites.
\end{proof}

\begin{remark}
The ordinary extension test, allowing states merely invariant
under the local permutations, can depend on dimension. The
normalized two-body alternating projector has swap moment $-1$.
In dimension three it admits an extension to two copies of the
second site by the completely alternating three-body state.
In dimension two that extension would have both swaps involving
the first site equal to $-1$ on its support, forcing total
antisymmetry, which is impossible. Compare the general bound of
Johnson and Viola \cite[Theorem~III.7]{JV}.
\end{remark}

\subsection{A partition with at most one unrestricted group}
For completeness we explain why the extensions suffice to recover
separability. If the state in dimension $D$ is a mixture of
products on $s$ singletons and one remaining group, extend each
singleton pure state to its $m$-fold power in the decomposition.
For full separability take all sites as singletons. By
Theorem~\ref{thm:bose} these extensions descend to $d$ for every
$m$. For a positive operator $Z$ supported on $\sym^m H_d$ and
an arbitrary reference space $R$, consider the channel on the
first factor given by
\begin{equation}\label{eq:mp}
 \dim(\sym^m H_d)\int \proj v\otimes
 \bra{v^{\otimes m}}Z\ket{v^{\otimes m}}\,d\nu(v)
     = \frac{m Z_{1R}+I_d\otimes Z_R}{m+d}.
\end{equation}
Here $\nu$ is uniform on unit vectors. To verify the identity,
use $\int\proj{v^{\otimes(m+1)}}d\nu(v)=
P_{\mathrm{sym}}^{m+1}/\dim(\sym^{m+1} H_d)$ by irreducibility
and trace. In the partial trace with $Z$ the symmetrizer reduces
to the average of the identity and the $m$ swaps with the output
slot, since the inputs are symmetric. Their contributions are
$I_d\otimes Z_R$ and $m Z_{1R}$, and the dimension ratio gives
\eqref{eq:mp}. This identity and count are due to
Navascu\'es, Owari and Plenio \cite[Theorem~2, Eqs.~(55)--(59)]{NOP}.

On a state the trace norm error from keeping a single copy is at
most $2d/(m+d)$. Apply the channels to all $s$ groups and telescope
using trace norm contractivity. The result is separable across
the desired partition, at trace norm distance at most $2sd/(m+d)$
from $\rho_d$. Taking $m\to\infty$ and using closedness of the
convex hull of the compact product set proves descent.

\subsection{What is special about height two}
Suppose $d=2$ and a partition has at least three groups. As above,
work termwise with a pure group product of height at most two in
dimension $D$. Let $L_i$ be the joint span of the supports of all
one-site reductions in group $i$. For representatives $x,y,z$ from
three distinct $L_i$ we have
\[
                         x\wedge y\wedge z=0.
\]
Indeed the three-site state for sites in distinct groups is a
product of its reductions. Its alternating projection has zero
expectation. This gives the assertion on the individual supports,
and multilinearity gives it on their spans.

If the joint span of the $L_i$ has dimension at most two, embed
it in $H_2$ and twirl. Otherwise choose independent $x\in L_1$,
$y\in L_2$, relabeling the groups. Such a pair exists since the
spaces are nonzero and the total span has dimension greater than
two. Every $L_j$ for $j\ge3$ lies in $E=\operatorname{span}(x,y)$.
There is a $z$ outside $E$ in one of $L_1,L_2$, say $L_1$.
Using $z,y$ forces every such $L_j$ into
$E\cap\operatorname{span}(z,y)=\CC y$. Using $y$ from $L_3$
and $x,z$ in turn forces $L_2$ into the same line. All but the
first group thus consist of copies of a single pure vector.
The preceding singleton argument descends this refined partition.
Forgetting the refinement finishes the positive direction of
Theorem~\ref{thm:partition} for separability.

\section{A dimension-independent test for one transposed site}
\label{sec:one}

\begin{theorem}\label{thm:single}
PPT on any fixed singleton cut is equivalent in all dimensions in
which the moments are realized. It is tested by a matrix of order
$(n-1)!$ with entries drawn directly from the moments.
\end{theorem}

\begin{proof}
Transpose the last site and put $X=\rho_a^\Gamma$.
For $i<n$ let $J_i$ insert $\Omega=\sum_{u=1}^a\ket{uu}$ in
positions $i,n$ of an $(n-2)$-fold tensor, keeping the other
positions in order. Put $W=\sum_{i<n}\ran J_i$. The partial
transpose of a permutation moving the last position has the form
$J_i V_\pi J_j^*$ for some $i,j$ and $\pi\in S_{n-2}$, by
tracking the two wires at the transposed position. Every such
triple arises. Permutations fixing the last site preserve $W$.
Thus $W$ reduces $X$. This decomposition and the insertion maps
are standard in the algebra of partially transposed permutations
\cite{SHM}. In the harmonic Gram test of \cite[Lemma~3.1]{WB},
the matrix below is the depth-one block. No opposite colors remain
after a contraction, so the residual harmonic projector is the
identity. The new simplification on a singleton cut is automatic
positivity of the depth-zero sector.

First $X|_{W^\perp}$ is automatically positive. Lift
$\sqrt{\rho_a}$ to the group algebra by Schur--Weyl duality and
take the adjoint product to obtain a positive lift of $\rho_a$.
Restrict its coefficients to $S_{n-1}$. This preserves positivity
since in the left regular representation it is compression to the
subgroup, and the regular representation is faithful. The image of
this restriction agrees with $X$ on $W^\perp$.

On $W$ positivity is equivalent to positivity of the block matrix
$M=[J_i^*XJ_j]_{i,j<n}$. Each block is in the image $\mathcal A$
of $\CC S_{n-2}$ since the $J_i$ intertwine the ordinary action
with the mixed action and $X$ commutes with the latter. Form the
scalar matrix
\begin{equation}\label{eq:singleton}
   G_{i\sigma,j\tau}=
       \tr\big((J_i V_\sigma)^* X(J_j V_\tau)\big),
       \qquad \sigma,\tau\in S_{n-2}.
\end{equation}
Its entries are permutation moments. Indeed cyclicity and moving
the partial transpose back give the expectation of
$(J_j V_{\tau\sigma^{-1}}J_i^*)^\Gamma$, a single permutation.
With the unnormalized $\Omega$ no dimension factor occurs.

If $M\succeq0$ then $G\succeq0$. Conversely $G\succeq0$ tests
$\tr(Z^*MZ)\ge0$ for every column $Z\in\mathcal A^{n-1}$. A
negative spectral projection of $M$ belongs to
$\mat_{n-1}(\mathcal A)$ by polynomial interpolation. Applying
the test to every column of that projection and summing contradicts
negativity unless the projection is zero. Thus $G\succeq0$ suffices.
This proof also works for $n=2$ with a scalar zero-slot algebra.
\end{proof}

\subsection{A finite test for separability on the same cut}
For the same singleton there is an exact semidefinite
representation. Fix a unit vector $e$ for that site. An invariant
state is separable on this cut precisely when its moments have the form
\begin{equation}\label{eq:fixed}
        y_\pi=\tr(B\,\bra e V_\pi\ket e),\qquad B\succeq0,\quad
        \tr B=1
\end{equation}
on the remaining $n-1$ sites. Indeed every pure singleton can be
rotated to $e$ before twirling the product, with the same rotation
on the other factor. Conversely twirl $\proj e\otimes B$. This
fixed-vector reduction already appears in the tripartite setting
\cite{EW}.

Here is a dimension-independent version of this test on matched
data. Split each of the remaining sites as $\CC e\oplus e^\perp$.
In the sector with $k$ positions in $e^\perp$ label the summands
by the $k$-subsets $I$ of the remaining sites. The compressed
permutation in \eqref{eq:fixed} is zero on that summand if
$\pi(I)$ hits the singleton. Otherwise it takes $I$ to $\pi(I)$
and permutes the $k$ surviving letters by their induced order.
These matrices preserve $k$. Use for each induced order the left
regular matrix of $S_k$, of order $k!$. This gives explicit
coefficient matrices for one positive variable of order
$\binom{n-1}k k!$ per $k$, with traces summing to one.

To see exactness, in any dimension $a\ge n$ the permutation action
on $(e^\perp)^{\otimes k}$ contains the regular representation
by using distinct letters. Conversely any finite representation
of $S_k$ is a subrepresentation of a sum of regular representations.
One may discard off-diagonal blocks between copies and sum their
positive diagonal blocks without changing the moments. Thus this
test is equivalent to \eqref{eq:fixed} in dimension $a\ge n$.
Theorem~\ref{thm:partition}, whose positive direction has already
been proved, transfers the answer to every smaller dimension in
which the input data are physical.

\section{Two nonsingleton groups}\label{sec:two}
Let the groups $A,B$ have sizes $2\le p\le q$, put $r=q-p$, and
consider the subspace
\[
                 S=\sym^p H_a\otimes\sym^q H_a .
\]
Every vector in $S$ has height at most two, since any three sites
contain two in the same symmetric group. For an operator supported
on $S$ let $f_j$ be the expectation of $j$ disjoint cross swaps.
The choices of the positions are immaterial. On the invariant
operators these numbers together with the trace determine every
moment, since the double cosets of $S_p\times S_q$ are indexed by
the number of positions crossing in each direction.

\begin{lemma}\label{lem:ratio}
Every positive operator supported on $S$ that is PPT across $A|B$
satisfies
\begin{equation}\label{eq:bound}
                 (r+1)f_p\le(a+r)f_{p-1}.
\end{equation}
The ratio $(a+r)/(r+1)$ is the exact supremum of $f_p/f_{p-1}$
when $f_{p-1}>0$, even among block products.
\end{lemma}
\begin{proof}
Partially transpose the first group. The result is positive and
still supported on $S$, since the two symmetric projectors are
real. Contract $p-1$ pairs against $\Omega$. The residual operator
is positive with trace $f_{p-1}$ and support in
$H_a\otimes\sym^{r+1}H_a$. The last contraction $C$ on this space
and its adjoint are
\[
 (Cu)_z=\sum_i u_{i,iz},\qquad
 (C^*w)_{i,j}=\frac1{r+1}\sum_{\ell=1}^{r+1}
               \delta_{i,j_\ell}w_{j\setminus\ell},
\]
where $z,j$ are words of lengths $r,r+1$ and $j\setminus\ell$
deletes the indicated position. Therefore
$CC^*=(a+r)I/(r+1)$. The trace after that contraction is $f_p$.
This proves \eqref{eq:bound}. The same bound follows by conditioning
on the first contractions and using the isotropic sharability
bound of Johnson and Viola \cite[Theorem~III.8]{JV}.

For sharpness work in dimension $D$ and use letters $1,\ldots,D$.
For $t>0$ set
\begin{align*}
  \alpha_t &= t\ket{1^p}+\sum_{i=2}^D\ket{i^p},\\
  \beta_t &= \ket{1^q}+\frac{t}{r+1}
         \sum_{i=2}^D\sum_{w\in W_i}\ket w ,
\end{align*}
where $W_i$ consists of all words with $p$ letters $i$ and $r$
letters $1$. Use the normalized product and put
$N=\norm{\alpha_t}^2\norm{\beta_t}^2$. Direct contraction gives
\begin{align}
 N&=(t^2+D-1)\left(1+\frac{t^2(D-1)}{(r+1)^2}\binom qp\right),
 \nonumber\\
 Nf_p&=\frac{t^2}{(r+1)^2}
       \left((D+r)^2+t^2(D-1)\binom rp\right),\label{eq:seeds}\\
 Nf_{p-1}&=\frac{t^2}{(r+1)^2}
       \left((r+1)(D+r)+t^2(D-1)\binom{r+1}p\right).
 \nonumber
\end{align}
After $p$ contractions the all-$1$ word has amplitude
$t(D+r)/(r+1)$. The remaining possible words contain $p$ copies
of a letter $i>1$ and have amplitude $t^2/(r+1)$. After $p-1$
contractions the last left letter distinguishes the terms. Letter
$1$ contributes $t^2$ and the terms with $p$ copies of another
letter. Each other left letter contributes $t^2/(r+1)$ to the
squared norm. This also covers $r=0$ with impossible binomials
zero. The ratio tends to $(D+r)/(r+1)$ as $t\downarrow0$.
\end{proof}

\begin{proposition}\label{prop:attain}
The supremum in Lemma~\ref{lem:ratio} is attained on block products
exactly when $p\ge3$ or $p=2$ and $q$ is even.
\end{proposition}
\begin{proof}
In the stated cases choose residues $b_i\in\{0,\ldots,p-2\}$ whose
sum is the least nonnegative residue of $r$ modulo $p$. The first
two coordinates suffice, since that residue is zero for $p=2$ in
the even case and $2(p-2)\ge p-1$ for $p\ge3$. For occupation
vectors $v$ define $h(v)=0$ unless $v_i\equiv b_i\bmod p$ for all
$i$, and otherwise put
\[
 h(v)=\prod_{i=1}^a\ \prod_{s=0}^{(v_i-b_i)/p-1}(b_i+sp+1).
\]
Then $h(v+p e_i)=(v_i+1)h(v)$. Use left vector
$\sum_i\ket{i^p}$ and right vector with word amplitudes
$h(\operatorname{occ}(w))$. The vector after $p-1$ contractions
has entry $h(\operatorname{occ}(j)+(p-1)e_i)$ at $(i,j)$.
It vanishes if $j$ contains no $i$, by the forbidden residue $p-1$.
Otherwise it equals the number of copies of $i$ times
$h(\operatorname{occ}(j)-e_i)$. Thus this vector is $(r+1)C^*w$
for the nonzero $r$-site vector with the same amplitude rule.
It attains the operator norm.

For $p=2$ write the partially conjugated product as $f(x)g(y)$ in
symmetric polynomial coordinates, with $f(x)=x^T Bx$, $B=B^T$.
One contraction is proportional to $x^T B\nabla g$.
At equality with $f_1>0$ it must belong to the range of $C^*$,
so $B\nabla g=yw$ with $w\ne0$. The right side spans $H_a$ as
$y$ varies. Hence $B$ is invertible. Put $Q=y^T B^{-1}y$.
Euler's identity gives $qg=Qw$ and $2Q\nabla g=qg\nabla Q$,
so the rational function $g^2/Q^q$ is a nonzero constant. A
nondegenerate quadratic in at least two variables is square-free.
Unique factorization rules out odd $q$. This argument also excludes
equality for any separable mixture with $f_1>0$, since each
positive term would have to attain equality.
\end{proof}

\subsection{A simultaneous gap in every smaller dimension}
Normalize and twirl the product in \eqref{eq:seeds}. Subtraction
in dimension $d<D$ gives
\begin{align*}
 &\frac{(r+1)^2N}{t^2}\big((r+1)f_p-(d+r)f_{p-1}\big)\\
 &\hspace{7mm}=(r+1)(D+r)(D-d)-t^2(D-1)(d+p-1)\binom{r+1}p .
\end{align*}
Choose
\begin{equation}\label{eq:small}
                  t=\frac1{(D+p)(1+\binom{r+1}p)}.
\end{equation}
The subtracted term is less than one. The moments have height at
most two, so a state exists in \emph{every} dimension $d\ge2$.
Its two symmetric projections retain expectation one. For $d<D$
it is NPT across $A|B$ by Lemma~\ref{lem:ratio}.

In this subspace biseparability coincides with separability across
$A|B$ by the symmetric-support lemma \cite[Lemma~2]{ADTA}.
Indeed every product in a biseparable decomposition lies in $S$.
Any different cut splits a group. Two sites of that group on
opposite sides have independent one-site reductions with swap
expectation one. Those reductions are identical and pure.
Symmetry propagates purity throughout the split group, which thus
factors off. Consequently the descended state is genuinely
multipartite entangled. This proves the fixed-cut negative direction
and also shows that a mixture over any specified nonempty family of
cuts is dimension independent exactly when every cut in the family
isolates one site, for mixtures of separable states.

\subsection{A witness against all PPT mixtures}
For $p=2$ the same construction proves more.
\begin{lemma}\label{lem:mixture}
On $\sym^2 H_a\otimes\sym^q H_a$ every PPT mixture satisfies
\[
                      (q-1)f_2\le(a+q-2) f_1 .
\]
\end{lemma}
\begin{proof}
The inequality holds on the original cut by Lemma~\ref{lem:ratio}.
Every term on another cut has the same support by positivity.
Color the positions according to that cut. Choose two positions
from $B$ so that the four selected positions are neither monochrome
nor separated exactly by $A|B$. If $A$ is split, take any two.
Otherwise $B$ is split and we take one of each color.

If possible, match the two groups so one pair crosses colors
and the other has equal colors. The partial transpose of the
double swap is then $\proj{\Omega}$ on the first pair times a
swap on the second. Its expectation in the positive transposed
operator is between $-f_1$ and $f_1$, with $f_1\ge0$. The only
remaining case has one of each color in each group. Both colors
then occur once on each side. On the four-site marginal,
one can use the commutator test
\[
        (x,\bar x,y,\bar y)\ \longmapsto\
        [\proj x,\proj y]/\sqrt2 .
\]
Here is a direct verification. Twirl the marginal first, preserving
support, moments and PPT. The displayed expression is linear on
the four tensor positions. The expectation of its squared norm
on a transposed twirl of two coherent powers of unit vectors is
$z(1-z)$, where $z=|\ip xy|^2$. The corresponding moments are
$1,z,z^2$. These twirls span the invariant operators on two
symmetric pairs since the three moments determine them and one
can choose three distinct values of $z$. Thus the test evaluates
to $f_1-f_2$ on the marginal in question. Its nonnegativity and
the single opposite-color contraction $f_1\ge0$ finish the proof.
\end{proof}

The choice \eqref{eq:small} violates this inequality in every
smaller dimension. This proves Theorem~\ref{thm:mixtures} for
$n\ge4$. For $n=2,3$ use the singleton results term by term,
as justified after Lemma~\ref{lem:height}.

\section{Two transitions on the same ray}\label{sec:phase}
For $p=2$ and odd $q\ge3$, dimension can change the answer
twice. For local dimension two, Breuer \cite[Sec.~IV, Theorems~1--2]{Bre}
already established the PPT versus separability distinction between
odd and even $q$ for these spin representations. Here we fix the
moments as the dimension varies. The same two numbers can describe NPT entanglement,
PPT entanglement, and separability across the specified groups,
in that order.

\begin{theorem}\label{thm:phase}
Fix $d\ge2$, $q\ge3$ odd. For every sufficiently small $b>0$
the trace-one moments
\[
             f_1=b,\qquad f_2=\frac{d+q-2}{q-1}b
\]
are realized on $S$ in every dimension $a\ge2$. Across $2|q$ the
unique invariant realization is NPT for $a<d$, PPT entangled for
$a=d$, and separable for $a>d$. At $a=d$ it is genuinely multipartite
entangled and belongs to the PPT mixtures. All three regimes
occur for $d\ge3$. Every other cut is NPT in every dimension.
\end{theorem}
\begin{proof}
In $D=d+1$ the product of \eqref{eq:seeds}, \eqref{eq:small}
has strictly greater slope $f_2/f_1$ than the prescribed one.
The product of
$(\ket{12}+\ket{21})/\sqrt2$ and $\ket{1^q}$ gives the point
$(1/2,0)$, and orthogonal powers give the origin. The triangle of
these three separable twirls contains the required short segment.
Ascend to every $a>d$, and use height two to descend the moments
to $a\le d$. Lemma~\ref{lem:ratio} proves the NPT assertion,
and Proposition~\ref{prop:attain} the lack of separability at $d$.
Every other cut would require $f_2\le f_1$ for PPT by the preceding
mixture argument, while the slope here exceeds one.

For PPT at $d$, the partial transpose of the orthogonal-power
twirl is positive and has zero contraction moments. For the other
endpoint use the normalized projector $Y$ onto
\[
 \left\{ (x\cdot y)^2g(y): g\in\sym^{q-2}H_d\right\}
     \subset\sym^2\overline H_d\otimes\sym^q H_d
\]
in symmetric polynomial coordinates. This is invariant under the
conjugate action on the first group and the ordinary action on the
second. Multiplication by $x\cdot y$ is the adjoint of a single
contraction in the inherited tensor norm. The latter is the mixed
derivative $\sum_i\partial_{x_i}\partial_{y_i}/(2q)$ in this
bidegree. It maps $(x\cdot y)^2g$ to
$(d+q-1)(x\cdot y)g/q$. Thus $Y^\Gamma$ has first moment
$(d+q-1)/q$ and second moment $(d+q-2)/(q-1)$ times the first,
by equality in the last contraction. The appropriate convex
combination of the orthogonal-power twirl and $Y^\Gamma$ has
the prescribed moments. It equals the previously constructed
positive state by uniqueness among invariant Hermitian operators.
Its partial transpose is manifestly positive. The symmetric-support
argument above gives genuine multipartite entanglement.
\end{proof}

\begin{example}
Take $q=d=3$ and $(f_1,f_2)=(1/8,1/4)$. In dimension four use
$t=1/2$ in \eqref{eq:seeds}, giving $(43/325,4/13)$.
Use weights $13/16,7/200,61/400$ on this point, $(1/2,0)$ and
the origin. In dimension three the weight on $Y^\Gamma$ in the
proof is $3/40$. In dimension two the bound is
$f_2\le 3f_1/2$. Moreover in every dimension every other cut
is NPT since the proof of Lemma~\ref{lem:mixture} on another
cut would require $f_2\le f_1$.
\end{example}

\section{Completing the classifications}
For a fixed partition with two nonsingleton groups and $d\ge3$,
apply \eqref{eq:seeds}, \eqref{eq:small} to those two entire
groups. Append any necessary additional sites in a common pure
power before twirling. The resulting vector has height at most
three, since four sites contain two from the same one of the
three symmetric groups. The larger state is product-separable
over the desired partition. The descended marginal on the two
distinguished groups is genuinely multipartite entangled, so the
smaller state cannot be separable over the partition. If the
partition consists of just the two groups, height two suffices.
Together with the positive directions this finishes
Theorem~\ref{thm:partition}.

A state is $k$-separable if it is a mixture of products over
partitions with at least $k$ groups. Its entanglement depth is at
most $k$ if it is a mixture of products over partitions whose
groups each have size at most $k$. In each case the partitions
are allowed to vary.

\begin{corollary}\label{cor:depth}
Let $1\le k\le n$ and $2\le d<D$. The properties in the left
column fail to agree on some matched pair exactly in the
respective ranges at right.
\[
\begin{array}{ll}
\toprule
\text{property} &\text{range of failure}\\
\midrule
 k\text{-separability} &
       2\le k\le n-2,\quad (d\ge3\ \text{or}\ k=2)\\
 \text{depth at most } k &
       n\ge4,\quad 2\le k<n,\quad(d\ge3\ \text{or}\ 2k\ge n)\\
\bottomrule
\end{array}
\]
\end{corollary}
\begin{proof}
For $k$-separability in the indicated range use two groups of
sizes $2,n-k$ with $k-2$ padding sites as above. The distinguished
$n-k+2$ sites cannot all lie in a single group of any partition
into at least $k$ groups. Their marginal in any such mixture is
biseparable, impossible after descent. If $d=2$ the construction
only uses $k=2$, with no padding.

For depth, when $2k\ge n$ use two groups of sizes
$\lfloor n/2\rfloor,\lceil n/2\rceil$. Their total size exceeds
$k$ and each has size at most $k$. If $2k<n$ and $d\ge3$ use two
groups of size $k$ and pad. The distinguished marginal again has
more than $k$ sites, ruling out this depth in the lower dimension.
In all remaining cases the property is automatic or every allowed
partition satisfies Theorem~\ref{thm:partition}. Descend termwise
using Lemma~\ref{lem:height}.
\end{proof}

\subsection*{Checks and limits}
The accompanying Python script checks the four-site ensembles
of Section~\ref{sec:line} on all 24 permutations, including the
balanced thresholds for $2\le a\le10$. It separately reconstructs
the physical matrices at $x=1/4,5/17,7/23,1/3$ for $a=2,3,4$
and tests each partial transpose by exact arithmetic. These finite
tests illustrate the proofs. The classifications concern matched
moments and do not give a membership test for arbitrary PPT
mixtures.

\subsection*{AI disclosure}
The author used OpenAI Codex in the research, calculations,
manuscript preparation and verification. This unrefereed preprint
has not undergone independent human peer review.

\end{document}